\documentclass[11pt,a4paper]{article}
\usepackage[margin=18.5mm,top=21mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{etoolbox}
\usepackage{mdframed}
\usepackage{graphicx}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\usepackage{titling}
\AtBeginEnvironment{proof}{%
  \setlength{\parskip}{0.05em}%
  \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 3pt minus 3pt}%
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newtheorem{corollary}{Corollary}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\CA}{\mathrm{CA}}
\newcommand{\Li}{\operatorname{Li}}
\title{Critical Contact Sets of Higher-Order Colossally Abundant Numbers:\\Curvature, Sparsity and Cofinal Jumps}
\author{Louis Milhiet}
\date{January 2027}
\hypersetup{
  pdftitle={Critical Contact Sets of Higher-Order Colossally Abundant Numbers: Curvature, Sparsity and Cofinal Jumps},
  pdfauthor={Louis Milhiet},
  pdfsubject={Independent researcher; 2020 MSC: Primary 11N64; Secondary 11A25, 11N36, 11N05},
  pdfkeywords={colossally abundant numbers, critical curvature, contact density, sieve methods, prime gaps}
}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
We prove an unconditional critical-sparsity theorem for contact sets of classical colossally abundant (CA) numbers, without the Riemann hypothesis, any prime-gap hypothesis, or cofinality, and we apply it to arithmetic families. For fixed $k\in\N^*$ and $f$ regular on $I=[\log n_*,+\infty[$, write
\[
(x_i,y_i)=\bigl(f(\log a_i),\rho(a_i)^k\bigr),
\qquad
\rho(a_i)=\frac{\sigma(a_i)}{a_i},
\]
where $a_i$ enumerates the classical CA tail, and define
\[
K_f(t)=-t\,\frac{d}{dt}\Bigl(\log f'(t)\Bigr)
=-\frac{t f''(t)}{f'(t)}.
\]
The main result is
\[
\lim_{t\to+\infty}K_f(t)=1
\quad\Longrightarrow\quad
\lim_{N\to+\infty}D_N=0,
\]
where $D_N$ is the fraction of the first $N$ tail points on the upper supporting hull. The arithmetic applications are that $A_k(a,\beta)$ and $Q_k(a,\eta)$ are cofinal and have zero relative CA density, and that their mean completed-face lengths and mean distinct-prime-factor jump sizes diverge at critical curvature, likewise without the Riemann hypothesis or a prime-gap hypothesis. The proof combines ordered supporting-slope intervals with an upper-bound prime-tuple sieve. We also establish a clean-prime slope expansion and unbounded prime-factor jumps for cofinal contact sets of positive limiting curvature. A short finite-prefix illustration is included; numerical computations are not used as proof.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}
Musin's higher-order colossally abundant numbers \cite{musin2} are defined by supporting lines in transformed coordinates. For power abscissas $f(t)=t^\alpha$, $\alpha\in]0,1[$, \cite{paper1} proves unbounded prime-factor jumps. Paper II proves margin conservation and, under its fixed-block prime-gap hypothesis (PG), obtains $D_N\to\alpha$ and related contact statistics \cite{paper2}. Since $K_f=1-\alpha$, the critical limit $K_f\to1$ corresponds formally to $\alpha\to0^+$, where that conditional density prediction also tends to zero.

The present article proves the corresponding zero-density conclusion unconditionally for regular, genuinely increasing transformations with $K_f(t)\to1$, without PG, the Riemann hypothesis, or cofinality. This is not an endpoint substitution: at $\alpha=0$, outside the stated open interval, the power abscissa is constant and hence inadmissible, while $\alpha=1$ is a different endpoint with $K_f=0$. Rather than specializing Paper II's conditional statistics, the proof uses ordered supporting-slope intervals and an upper-bound prime-tuple sieve.

Put $I=[\log n_*,+\infty[$ and call $f$ regular when $f\in C^2(I)$ and $f'>0$ on the interior of $I$. For fixed $k\in\N^*$ and regular $f$, write
\[
(x_i,y_i)=\bigl(f(\log a_i),\rho(a_i)^k\bigr).
\]
Let $D_N$ be the fraction of the first $N$ tail points lying on the upper supporting hull, and define
\[
K_f(t)=-t\,\frac{d}{dt}\Bigl(\log f'(t)\Bigr)
=-\frac{t f''(t)}{f'(t)}
\qquad(t\in I,\ f'(t)>0).
\]
The principal result (Theorem~\ref{thm:main}) is
\[
\boxed{ \lim_{t\to+\infty}K_f(t)=1\quad\Longrightarrow\quad\lim_{N\to+\infty}D_N=0 }
\]
without the Riemann hypothesis, a prime-gap hypothesis, or cofinality. More generally, for regular $f$ with $\lim_{t\to+\infty}K_f(t)=\kappa\in\R$, Theorem~\ref{thm:main} gives the independent implication
\[
\frac{1}{N}\sum_{i\le N}H_i\longrightarrow0
\quad\Longrightarrow\quad
D_N\longrightarrow0,
\]
where $H_i$ is the normalized supporting margin defined in \S\ref{sec:sparsity}; Lemma~\ref{lem:collapse} supplies the premise when $\kappa=1$. For powers, $K_f=1-\alpha$; the arithmetic families below have limiting curvature one.

The other main results are as follows. Here $z_N$ is the CA event coordinate from Lemma~\ref{lem:full}.
\begin{enumerate}
\item Theorem~\ref{thm:expansion} gives the clean-prime expansion with leading term $K_f(p)-\frac{q-p}{\log p}$. Theorem~\ref{thm:cofinal} proves unbounded jumps for cofinal contact sets of positive limiting curvature.
\item Corollary~\ref{cor:faces} proves divergence of mean completed-face lengths and distinct prime-factor jumps at critical curvature, together with asymptotic concentration of transition-weighted completed-face mass above every fixed jump size.
\item Corollary~\ref{cor:families} applies the density and completed-face conclusions to the arithmetic families $A_k(a,\beta)$ and $Q_k(a,\eta)$.
\end{enumerate}

\subsection{Relation to the literature}\label{subsec:literature}
For the arithmetic families, Musin v2 \cite{musin2}, Theorems~3.2 and~3.4, gives infinitude and first-contact growth. Theorem~3.6 gives prime-parameter windows and uniqueness in the concave range, while Corollary~3.7 gives effective divisibility and divisibility chains; these version-specific statements are not interchangeable with those in v1. Mastrostefano's short-interval theorem \cite{mastro} supplies the clean prime clusters used for cofinal jumps. The anti-concentration lemma uses the classical Selberg sieve as recalled by Lichtman--Ter\"av\"ainen \cite{lichtman}.

\section{Notations and classical transitions}\label{sec:notations}
Write $\N^*=\{1,2,\ldots\}$. For $n\in\N^*$, put
\[
\sigma(n)=\sum_{d\mid n}d,
\qquad
\rho(n)=\frac{\sigma(n)}{n},
\qquad
t(n)=\log n.
\]
A positive integer $n$ is classical CA if, for some $\varepsilon>0$,
\[
\frac{\rho(n)}{n^\varepsilon}\ge\frac{\rho(m)}{m^\varepsilon}
\qquad\text{for every positive integer }m.
\]
Denote the set of all such integers by $\CA$; all tied maximizers are included. Let
\[
n_*=55440,\qquad D=\{n\in\CA\mid n\ge n_*\},\qquad a_1=n_*<a_2<\cdots,
\]
and put $t_i=t(a_i)$. Call $a_1$ the reference. Put $I=[\log n_*,+\infty[$. Throughout, call $f$ \emph{regular} if $f\in C^2(I)$ and $f'(t)>0$ for every $t\in]\log n_*,+\infty[$. Regular functions are strictly increasing on $I$. For fixed $k\in\N^*$ and a regular $f$, write
\[
X(n)=f(t(n)),\qquad Y(n)=\rho(n)^k,\qquad x_i=X(a_i),\qquad y_i=Y(a_i).
\]
For a regular $f$, define
\[
K_f(t)=-t\,\frac{d}{dt}\Bigl(\log f'(t)\Bigr)
=-\frac{t f''(t)}{f'(t)}
\qquad(t\in I,\ f'(t)>0).
\]
Regularity makes $X(a_i)$ strictly increasing and all secant denominators positive.

Define the nonreference upper contacts by
\[
C_{k,f}=\left\{a\in D\setminus\{n_*\}:\ \exists\,\lambda\ge0\ \text{such that}\quad
Y(a)-\lambda X(a)=\max_{m\in D}\bigl(Y(m)-\lambda X(m)\bigr)\right\}.
\]
The reference is included in the maximization domain but excluded from $C_{k,f}$. For $f(t)=t^\alpha$ with $\alpha\in]0,1[$, write $C_{k,\alpha}=C_{k,f}$. Define
\[
I_i=\mathbf{1}_{\{a_i\in C_{k,f}\}},
\qquad
D_N=\frac{1}{N}\sum_{i\le N}I_i.
\]
The reference is retained in the denominator but is not counted as a nonreference contact.

\begin{lemma}[Full-sequence estimates]\label{lem:full}
Put $R_i=\log\rho(a_i)$. For a prime $p$, an integer $b\in\N^*$, and a real $z>1$, define
\[
F(p,b)=\frac{\log\!\left(1+\frac{1}{p+\cdots+p^b}\right)}{\log p},
\qquad
\phi(z)=\frac{\log\!\left(1+\frac1z\right)}{\log z}.
\]
Increasing the exponent of $p$ from $b-1$ to $b$ changes $\log\rho(n)-\varepsilon\log n$ by
\[
\log\!\left(1+\frac{1}{p+\cdots+p^b}\right)-\varepsilon\log p,
\]
so $F(p,b)$ is the classical exponent-event threshold \cite{alaoglu}. Moreover,
\[
\phi'(z)=-\frac{1}{(\log z)^2}\left(\frac{\log z}{z(z+1)}+\frac{\log\!\left(1+\frac{1}{z}\right)}{z}\right)<0 .
\]
Consequently, every event $(p,b)$ has a unique coordinate $z>1$ satisfying $F(p,b)=\phi(z)$.
The transition $a_{i-1}\mapsto a_i$, for $i\ge2$, is called a numerical edge. Assign to it the coordinate $z_i$ of its event; at a double level, all three numerical edges receive the same coordinate. For completeness, let $z_1=\phi^{-1}(1/30)$ be the coordinate of the reference parameter established in Appendix~\ref{app:fullseq}. An untied first-prime event has $b=1$ and is the only event at its threshold; every other numerical edge is called exceptional. Then
\[
z_i\le z_{i+1}\quad(i\ge1),\qquad 0<t_i-t_{i-1}\le\log z_i\quad(i\ge2),
\]
and
\[
R_i-R_{i-1}=\phi(z_i)(t_i-t_{i-1})\qquad(i\ge2).
\]
As $Z\to+\infty$, at most $O\!\left(\frac{\sqrt Z}{\log Z}\right)$ edges with $z_i\le Z$ are exceptional. Moreover, as $i\to+\infty$,
\[
i=\pi(z_i)+O\!\left(\frac{\sqrt{z_i}}{\log z_i}+1\right),\qquad t_i=\theta(z_i)+O(\sqrt{z_i}),\qquad \rho(a_i)\sim e^{\gamma}\log z_i.
\]
Here $\pi$ is the prime-counting function, $\theta(z)=\sum_{p\le z}\log p$ is the Chebyshev function, and $\gamma$ is Euler's constant. In particular, $i\sim z_i/\log z_i$ and $t_i\sim z_i$.

The window-alignment assertion used below is the following precise statement. For every fixed $r\in\N^*$, all but $o(N)$ of the indices $r+1<i\le N-r$ have the property that the numerical edges $i-r,\ldots,i+r$ are untied first-prime events at consecutive primes; the finitely many boundary indices are excluded. For each such index there is a $j$ such that
\[
z_{i+h}=p_{j+h}\qquad(-r\le h\le r).
\]
\end{lemma}
\noindent\emph{Proof.} See Appendix~\ref{app:fullseq}.

\section{Curvature and local slopes}\label{sec:curvature}
For consecutive CA states, define the elementary slope
\[
s_i=\frac{y_i-y_{i-1}}{x_i-x_{i-1}}
=\frac{Y(a_i)-Y(a_{i-1})}{X(a_i)-X(a_{i-1})},
\]
indexed by the right vertex $i\ge2$. All slopes are positive.

\begin{theorem}[General clean-prime expansion]\label{thm:expansion}
Let $k\in\N^*$ and let $f$ be regular on $I$. Suppose $\lim_{t\to+\infty}K_f(t)=\kappa$ for some $\kappa\in\R$ and fix $C>0$. If $p<q$ are consecutive untied first-prime events with no intervening exceptional edge, and $q-p\le C\log p$, then, uniformly on these pairs as $p\to+\infty$,
\begin{equation}\label{eq:expansion}
\frac p{\log p}\log\frac{s_q}{s_p}=K_f(p)-\frac{q-p}{\log p}+o(1).
\end{equation}
Here $s_p,s_q$ denote the elementary slopes on the transition edges of the events $p,q$, respectively. For every fixed $\ell\ge1$, the abscissa widths of $\ell$ consecutive clean bounded-gap edges have ratios tending uniformly to one as the first prime tends to infinity.
\end{theorem}
\begin{proof}
Let $t$ be the log integer immediately before the $p$ event, $d=\log p$, $d'=\log q$, and put
\[
\Delta_k(w)=\left(1+\frac1w\right)^k-1,\qquad M_f(t,d)=\int_0^1f'(t+sd)\,ds.
\]
The exact identity is
\[
\log\frac{s_q}{s_p}=k\log\!\left(1+\frac{1}{p}\right)+\log\frac{\Delta_k(q)}{\Delta_k(p)}-\log\frac{d'}{d}+\log\frac{M_f(t,d)}{M_f(t+d,d')} .
\]
The first and third terms are $O_{k,C}\!\left(\frac1p\right)$. Since $(\log\Delta_k)'(w)=-\frac1w+O_k(w^{-2})$, the second equals $-\frac{q-p}{p}+O_{k,C}\!\left(\frac{(\log p)^2}{p^2}\right)$. For a first-prime event, $F(p,1)=\phi(p)$, so its coordinate is $p$. Lemma~\ref{lem:full} and the edge width $\log p$ therefore give $t\sim p$. For $\xi=t+O(d+d')$, integrating $(\log f')'(w)=-\frac{K_f(w)}{w}$ on the tail gives $\frac{f'(\xi)}{f'(t)}\to1$, hence $f''(\xi)=(-\kappa+o(1))\frac{f'(t)}{t}$. Second-order Taylor expansion at $t$ gives
\[
\frac{M_f(t,d)}{f'(t)}=1-\frac{\kappa d}{2t}+o\!\left(\frac{d}{t}\right),\qquad
\frac{M_f(t+d,d')}{f'(t)}=1-\frac{\kappa(2d+d')}{2t}+o\!\left(\frac{d}{t}\right)=1-\frac{3\kappa d}{2t}+o\!\left(\frac{d}{t}\right),
\]
because $\frac{d'}{d}\to1$. The last logarithm is therefore $\kappa\frac{\log p}{p}+o\!\left(\frac{\log p}{p}\right)$. This proves \eqref{eq:expansion}, since $K_f(p)=\kappa+o(1)$. For an edge with prime $r$ starting at $\tau$, its abscissa width is $(\log r)M_f(\tau,\log r)$. On a fixed clean block, prime-logarithm ratios and $M_f(\tau,\log r)/f'(t)$ tend uniformly to one by the same Taylor estimate. This proves the width assertion. Only fixed $k$ is treated; no global-support conclusion follows from this local expansion alone.
\end{proof}

Write $f(t)=\psi(u)$ with $u=\log t$. The exact curvatures are
\[
\begin{array}{c|c|c}
f(t)&K_f(t)&\text{limit}\\\hline
 t^\alpha,\ \alpha\in]0,1[&1-\alpha&1-\alpha\\[3pt]
 e^{au^\beta},\ \beta\in]0,1[&1-a\beta u^{\beta-1}+\frac{1-\beta}{u}&1\\[3pt]
 e^{a(\log u)^\eta},\ \eta>1&1+\dfrac{1-a\eta(\log u)^{\eta-1}-\frac{\eta-1}{\log u}}{u}&1\\[5pt]
 u^k&1-\frac{k-1}{u}&1
\end{array}
\]
Here $a>0$ and $k\in\N^*$; the limit column refers to $t\to+\infty$. The calculations are given in Appendix~\ref{app:curvature}.

\begin{figure}[H]
\centering
\includegraphics[width=.98\linewidth]{figures/contacts_condensed.pdf}
\caption{Computed contact anatomy for $A_1(1,1/2)$: (a) prefix hull and face lengths; (b) adjacent chords and $H^{\mathrm{ev}}_{38}$; (c) a $(L_{\rm left},L_{\rm right})=(1,2)$ contact with the exact width-weighted right chord. Here $\mathrm{ev}$ marks generated event states and their computed coordinates and margins, not a certified complete CA enumeration; global contact membership and exact tied-level exclusion are not certified. Equal weights $\frac12$ are asymptotic only.}\label{fig:contacts}
\end{figure}

\section{Unconditional critical sparsity}\label{sec:sparsity}
We now prove the main result, without the Riemann hypothesis or a prime-gap hypothesis. The strategy has two separate steps. First, Lemma~\ref{lem:sieve} bounds small affine slabs of fixed prime-gap blocks by the classical upper-bound sieve. Second, Lemma~\ref{lem:collapse} shows that $\lim_{t\to+\infty}K_f(t)=1$ forces the mean normalized supporting margin to vanish. Theorem~\ref{thm:main} combines them by testing the two actual adjacent faces of a contact.

\noindent In Lemma~\ref{lem:sieve} and Theorem~\ref{thm:main}, $\eta_0$ denotes a small positive tolerance, unrelated to the exponent $\eta>1$ in the family $Q_k(a,\eta)$.

\begin{lemma}[Sieve anti-concentration]\label{lem:sieve}
Let $r\in\N^*$, $K>0$, $v\in\R^r\setminus\{0\}$ and $c\in\R$ be fixed. For $g_j=\frac{p_{j+1}-p_j}{\log p_j}$ and $0<\eta_0\le1$,
\begin{equation}\label{eq:sieve}
\limsup_{X\to+\infty}\frac{1}{\pi(X)}\#\Biggl\{j:\ p_j\le X,\ \max_{0\le h<r}g_{j+h}\le K,\ \left|\sum_{h=0}^{r-1}v_{h+1}g_{j+h}-c\right|\le\eta_0\Biggr\}\ll_{r,K,v}\sqrt{\eta_0}.
\end{equation}
In particular, let $\mu_X$ be the empirical law of $(g_j,\ldots,g_{j+r-1})$ over $p_j\le X$. If $X_q\to+\infty$ and $\mu_{X_q}$ converges weakly to $\mu$, then, for every $B>0$,
\[
\mu\!\left(\left\{G\in[0,B]^r:\sum_{h=0}^{r-1}v_{h+1}G_h=c\right\}\right)=0.
\]
\end{lemma}
\begin{proof}
Put $s=r+1$ and $B_X=\lceil2rK\log X\rceil+1$. Discard roots $p_j<\frac{X}{(\log X)^2}$, whose number is $O\!\left(\frac{X}{(\log X)^2}\right)=o(\pi(X))$. Uniformly for the remaining bounded-gap blocks, $\frac{\log p_{j+h}}{\log X}=1+o(1)$, and their primes have the form $p_j+d_h$, with $0=d_0<d_1<\cdots<d_r\le B_X$. Write
\[
D=(d_1,\ldots,d_r)\in\Z^r
\]
for the offset vector, and let $\mathcal H(D)=\{0,d_1,\ldots,d_r\}$ be the associated shift pattern. Their integer gaps are $d_{h+1}-d_h$. The stated affine constraint implies
\[
\left|\sum_{h=0}^{r-1}v_{h+1}(d_{h+1}-d_h)-c\log X\right|
\le(\eta_0+o(1))\log X.
\]
The linear form in $d_1,\ldots,d_r$ is nonzero (the difference map is invertible). Let $\mathcal T_X$ be the set of ordered offset vectors $D$ with $0=d_0<d_1<\cdots<d_r\le B_X$ satisfying this slab inequality, and put
\[
\delta_X=\eta_0+o(1)+\frac1{\log X}.
\]
Fixing all but one coordinate with nonzero coefficient and counting possibilities for the last coordinate gives
\[
|\mathcal T_X|=O_{r,K,v}(\delta_X B_X^r).
\]
Distinctness and ordering only reduce the count.

We use the standard Selberg upper-bound sieve, in the form of Lichtman--Ter\"av\"ainen \cite{lichtman}, Lemma 2.3 (Friedlander--Iwaniec \cite{friedlander}, Theorem 7.16). For an offset vector $D$ with distinct shifts, it bounds the number of $n\le X$ with all $n+d_h$ prime by
\[
\ll_s\frac{X}{(\log X)^s}\,\mathfrak S(D),
\]
uniformly for these shifts. Write $\mathfrak S(D)$ for the singular series of the shift pattern $\mathcal H(D)$. Inadmissible patterns contribute nothing for the retained roots: a fixed prime at most $s$ would have to divide one of the larger primes. Explicitly,
\[
\mathfrak S(D)=\prod_{\ell\ \mathrm{prime}}
\left(1-\frac{\nu_\ell(D)}{\ell}\right)
\left(1-\frac1\ell\right)^{-s},
\]
where $\nu_\ell(D)$ counts the distinct residues of $\mathcal H(D)$ modulo $\ell$. We need the fixed-order second-moment bound
\begin{equation}\label{eq:singular}
\sum_{\substack{1\le d_1,\ldots,d_r\le B_X\\d_i\ \mathrm{distinct}}}
\mathfrak S(D)^2\ll_s B_X^r.
\end{equation}
Write
\[
V(n)=\frac{n}{\varphi(n)} .
\]
By \cite{lichtman}, Lemmas 2.4--2.5,
\[
\mathfrak S(D)\ll_s\prod_{0\le a<b\le r}V(|d_a-d_b|)^s,
\]
and, for every fixed integer $A\ge1$, $\sum_{n\le B_X}V(n)^A\ll_A B_X$. Let $N=\frac{s(s-1)}2$ and $w_{ab}=V(|d_a-d_b|)^s$. All these weights are at least $1$; enumerating them as $w_1,\ldots,w_N$ gives
\[
\Bigl(\prod_{j\le N}w_j\Bigr)^2
\le\max_j w_j^{2N}
\le\sum_{j\le N}w_j^{2N},
\]
applying this with $A=2sN$ bounds the left side of \eqref{eq:singular} by a constant times
$\sum_{a<b}\sum_D V(|d_a-d_b|)^A$. For each fixed pair $a<b$, freezing all offsets except one member of the pair and using $\sum_{n\le B_X}V(n)^A\ll_A B_X$ bounds the offset-vector sum by $O_A(B_X^r)$, because each difference occurs at most twice. Summing the fixed number $N$ of pairs proves \eqref{eq:singular}.

Cauchy--Schwarz, applied to the vector of ones and the vector of weights $\mathfrak S(D)$, now gives
\[
\sum_{D\in\mathcal T_X}\mathfrak S(D)\le |\mathcal T_X|^{1/2}\left(\sum_{D\in\mathcal T_X}\mathfrak S(D)^2\right)^{1/2}\ll_{r,K,v}(\delta_X B_X^r)^{1/2}(B_X^r)^{1/2}=\delta_X^{1/2}B_X^r .
\]
Multiplying by the uniform sieve factor $\frac{X}{(\log X)^s}$ and using $B_X\ll_{r,K}\log X$ gives \eqref{eq:sieve} by the PNT. Counting all prime constellations is an upper bound for counting consecutive prime constellations; no lower-bound sieve or Hardy--Littlewood asymptotic is needed. For the final assertion, fix $K>B$ and set
\[
U_{K,\eta_0}=\left\{G\in(-\infty,K)^r:\left|\sum_{h=0}^{r-1}v_{h+1}G_h-c\right|<\eta_0\right\}.
\]
The hyperplane section in the statement is contained in $U_{K,\eta_0}$. The Portmanteau theorem and \eqref{eq:sieve} give
\[
\mu(U_{K,\eta_0})\le\liminf_{q\to+\infty}\mu_{X_q}(U_{K,\eta_0})\ll_{r,K,v}\sqrt\eta_0.
\]
Letting $\eta_0\downarrow0$ proves the assertion.
\end{proof}

For $i\ge2$, denote the least left secant slope and the supremum of right secant slopes by $\ell_i$ and $r_i$. If $r_i=+\infty$, put $H_i=0$. Otherwise define the normalized supporting margin by
\[
H_i=i(\log\ell_i-\log r_i)_+,
\qquad H_1=0.
\]
Throughout, $H_i$ is computed from the unrestricted upper hull, including when only a subset of contacts is under discussion.

\begin{lemma}[General critical margin collapse]\label{lem:collapse}
Let $k\in\N^*$ and let $f$ be regular on $I$. If $\lim_{t\to+\infty}K_f(t)=1$, then unconditionally
\begin{equation}\label{eq:collapsemean}
\lim_{N\to+\infty}\frac{1}{N}\sum_{i\le N}H_i=0.
\end{equation}
No cofinality or bound on face lengths is required.
\end{lemma}
\begin{proof}
Let $R$ be the piecewise-linear interpolation of $R_i=\log\rho(a_i)$ from Lemma~\ref{lem:full}. On every elementary edge the classical identity of Lemma~\ref{lem:full} and the Cauchy mean-value theorem give $\xi_i\in(t_{i-1},t_i)$ such that $s_i=k\phi(z_i)\frac{e^{kR(\xi_i)}}{f'(\xi_i)}$. Since $\xi_i\sim z_i$, $\rho(a_i)\sim e^{\gamma}\log z_i$, and $(\log f')'(t)=-\frac{K_f(t)}{t}$, we get $s_i\sim h_0(z_i)$ with $h_0(z)=\frac{ke^{k\gamma}(\log z)^{k-1}}{zf'(z)}$. The identity
\[
z(\log h_0)'(z)=\frac{k-1}{\log z}-1+K_f(z),\qquad
\lim_{z\to+\infty}\left(\frac{k-1}{\log z}-1+K_f(z)\right)=0
\]
shows that $\log s_i=\log h_0(z_i)+o(1)$ has oscillation $o(1)$ on dyadic windows: for $\lfloor N/2\rfloor\le i\le N+1$, the ratios $\frac{z_i}{z_N}$ lie in a fixed compact subset of $]0,+\infty[$ because $z_i\sim i\log i$, and integration of $\log h_0$ gives
\begin{equation}\label{eq:oscillation}
\max_{\lfloor N/2\rfloor\le i\le N+1}\log s_i-
\min_{\lfloor N/2\rfloor\le i\le N+1}\log s_i=o(1).
\end{equation}
A positive margin occurs only at a global contact: $r_i\le\ell_i$ is the supporting condition. At a contact, $r_i\ge s_{i+1}$ and $\ell_i\le s_i$; for contacts $i<j$, the secant between them lies in $[\ell_j,r_i]$. Hence the intervals $[\log r_i,\log\ell_i]$ at contacts in $\lfloor N/2\rfloor<i\le N$ have disjoint interiors and lie in the oscillation interval of \eqref{eq:oscillation}. Therefore
\[
\frac1N\sum_{\lfloor N/2\rfloor<i\le N}H_i
\le\sum_{\substack{\lfloor N/2\rfloor<i\le N\\ i\ \mathrm{contact}}}(\log\ell_i-\log r_i)=o(1).
\]
Thus the half-prefix sum is at most $\epsilon N$ eventually for every fixed $\epsilon>0$. Iterating on $N,\lfloor N/2\rfloor,\lfloor N/4\rfloor,\ldots$, nonnegativity and the geometric series give total at most $2\epsilon N+O_\epsilon(1)$; letting $\epsilon\downarrow0$ proves \eqref{eq:collapsemean}. Only slope oscillation, not face locality, is used.
\end{proof}

\begin{mdframed}[linewidth=0.8pt,innerleftmargin=8pt,innerrightmargin=8pt,innertopmargin=6pt,innerbottommargin=6pt,skipabove=8pt,skipbelow=8pt,nobreak=true]
\begin{theorem}[Unconditional critical sparsity]\label{thm:main}
Let $k\in\N^*$ and let $f$ be regular on $I$. Suppose
\[
\lim_{t\to+\infty}K_f(t)=\kappa,
\qquad \kappa\in\R.
\]
If
\begin{equation}\label{eq:meancollapse}
\lim_{N\to+\infty}\frac{1}{N}\sum_{i\le N}H_i=0,
\end{equation}
then $\lim_{N\to+\infty}D_N=0$. In particular,
\[
\boxed{\ \lim_{t\to+\infty}K_f(t)=1\quad\Longrightarrow\quad \lim_{N\to+\infty}D_N=0\ }
\]
for every such $f$, without additional hypotheses and whether or not the contact set is cofinal. If $\kappa>1$, there are no upper contacts.
\end{theorem}
\end{mdframed}
\begin{proof}
If the contact set is finite, then $\lim_{N\to+\infty}D_N=0$ trivially. Assume henceforth that it is infinite, hence cofinal. All contacts, including zero-margin contacts, are retained. The reference can be included geometrically: existence of a support at any later contact gives a finite upper bound for reference-to-point secants, and a sufficiently steep line supports the reference. Consecutive cofinal contacts have a common supporting chord. To justify this even for general $f$, let their secant slope be $A$; it lies between the respective supporting slopes, so the chord dominates outside their interval. If an interior point were above, maximizing $Y-AX$ over the finite interior would give an intervening contact, a contradiction. Equality would also give an intervening contact. Thus the extreme left and right secants at an interior contact are precisely the two adjacent chord slopes (by the ordering of the consecutive supporting chords). Write $L_{\rm left}$ and $L_{\rm right}$ for the numbers of elementary edges in the left and right faces adjacent to the contact.

Fix $M\ge1$. Among roots through $N$, at most $\frac{2N}{M}+O(1)$ contacts have either adjacent length exceeding $M$: completed faces are disjoint in elementary edges, and at most one face crosses the right cutoff. The possible first contact costs $O(1)$. The fraction with $H_i>\eta_0$ tends to zero for each fixed $\eta_0>0$, by \eqref{eq:meancollapse}. The fraction with any exceptional transition within radius $M$ is $o(1)$ by Lemma~\ref{lem:full}. For the remaining clean windows exclude those having a normalized gap greater than $K$. Their upper density is $O\!\left(\frac{M}{K}\right)$ by Markov's inequality and the elementary normalized prime-gap mean
\[
\lim_{J\to+\infty}\frac1J\sum_{j\le J}g_j=1.
\]
Indeed $\frac{p_{j+1}}{p_j}\to1$ by the PNT; each $g_j$ is asymptotic to the logarithmic integral over $[p_j,p_{j+1}]$, and summing gives $\Li(p_{J+1})\sim J$. Fixed shifts and CA/prime alignment preserve this bound, also for the $O(M)$ boundary roots.

On the retained roots $i$, fix $1\le L_{\rm left},L_{\rm right}\le M$. For the clean block let $g_0$ denote the gap between the primes on edges $i$ and $i+1$ and $g_h$ the shifted gaps. Theorem~\ref{thm:expansion}, with the same width-averaging calculation as in the fixed-window argument, gives the following normalized logarithmic difference of the two specified chord slopes, uniformly on bounded-gap windows:
\begin{equation}\label{eq:slab}
H_i=g_0-\kappa
-\sum_{h=1}^{L_{\rm left}-1}\frac{L_{\rm left}-h}{L_{\rm left}}(\kappa-g_{-h})
-\sum_{h=1}^{L_{\rm right}-1}\frac{L_{\rm right}-h}{L_{\rm right}}(\kappa-g_h)+o(1).
\end{equation}
Here the $L_{\rm left}$ left and $L_{\rm right}$ right elementary slopes are averaged with asymptotically equal horizontal weights. In particular the coefficient of $g_0$ is one, even when either face is a singleton. The equality uses that $i$ is a contact, and remains valid if $H_i=0$. Consequently $H_i\le\eta_0$ imposes an affine slab of width $2\eta_0+o(1)$ on a block of $L_{\rm left}+L_{\rm right}-1$ consecutive normalized gaps. Lemma~\ref{lem:sieve}, applied for each of the finitely many $L_{\rm left},L_{\rm right}$, and the alignment lemma give
\begin{equation}\label{eq:limsup}
\limsup_{N\to+\infty}D_N\le2/M+O\!\left(\frac{M}{K}\right)+O_{M,K,\kappa}(\sqrt\eta_0).
\end{equation}
To see the conversion explicitly, take $X=z_{N+M}$, so $\pi(X)\sim N$ by Lemma~\ref{lem:full}. Each clean root with specified lengths corresponds injectively to the first prime of its block. The uniform $o(1)$ in \eqref{eq:slab} is at most $\eta_0$ for all sufficiently late roots. The finite prefix discarded has no effect on the limsup. First let $\eta_0\downarrow0$ at fixed $M,K$, then $K\to+\infty$ at fixed $M$, then $M\to+\infty$. This proves the implication.

If $\lim_{t\to+\infty}K_f(t)=1$, apply Lemma~\ref{lem:collapse} when the contact set is infinite (and hence cofinal); the finite case is immediate. If $\lim_{t\to+\infty}K_f(t)=\kappa>1$, choose $0<\epsilon<\kappa-1$. Integrating $(\log f')'(t)=-\frac{K_f(t)}{t}$ gives $f'(t)\ll t^{-1-\epsilon}$ eventually, so $f$ is bounded on a late tail. Since $f$ is continuous on the compact initial interval of $I$, it is bounded on all of $I$. Thus $X$ is bounded on $D$, whereas $Y=\rho(a_i)^k\to+\infty$. For every $\lambda\ge0$, $Y-\lambda X$ is unbounded above on $D$; no point of $D$, including the reference, is an upper contact. All uses of the sieve are at fixed tuple dimension; no interchange with a growing radius is involved.
\end{proof}

\section{Cofinal contacts, jumps and completed faces}\label{sec:cofinal}
For a cofinal contact set, write $b_j=a_{c_j}$ with $c_1<c_2<\cdots$, and define
\[
L_j=c_{j+1}-c_j,
\qquad
W_j=\omega\!\left(\frac{b_{j+1}}{b_j}\right)
\]
once divisibility is established. Here a completed face is the interval between two consecutive contacts; collinear supporting vertices are retained as separate contacts. Thus $L_j-1$ is the number of skipped CA states in the face from $b_j$ to $b_{j+1}$.

\begin{lemma}[Tie exclusion]\label{lem:tie}
If $f$ is eventually concave, every sufficiently late upper contact is the unique classical maximizer at some noncritical parameter; consequently, successive late contacts form a divisibility chain. If $f$ is concave on $I$, this holds for all contacts.
\end{lemma}
\begin{proof}
On a tied level, $R=c+\varepsilon t$. Let $t_-<t<t_+$ be the abscissae of the two endpoints and of an interior tied state, and put
\[
\lambda=\frac{t-t_-}{t_+-t_-},\qquad
\mu=\frac{f(t)-f(t_-)}{f(t_+)-f(t_-)}.
\]
Concavity of $f$ gives $\mu\ge\lambda$. Since $Y=e^{kR}=e^{kc}e^{k\varepsilon t}$ is strictly convex in $t$ and $Y(t_-)<Y(t_+)$,
\[
Y(t)<(1-\lambda)Y(t_-)+\lambda Y(t_+)
\le(1-\mu)Y(t_-)+\mu Y(t_+).
\]
Thus the interior tied state lies strictly below the transformed endpoint chord and cannot support.

The noninterior states at a tied level are unique maximizers on open noncritical intervals on the two sides of the critical value. If $n<m$ are two such contacts with parameters $\varepsilon_n,\varepsilon_m$, comparison of their classical objectives gives $\varepsilon_n>\varepsilon_m$. Decreasing the parameter increases all prime exponents, so $n\mid m$. The finitely many levels before eventual concavity do not affect the tail. This is the geometric version of the concavity mechanism in Musin v2 \cite{musin2}: Theorem~3.6 gives uniqueness and Corollary~3.7 gives the divisibility chain.
\end{proof}

\begin{theorem}[Cofinal positive-curvature contacts]\label{thm:cofinal}
Under the hypotheses of Theorem~\ref{thm:expansion} with $\kappa>0$, any cofinal subset of upper contacts satisfies, eventually, $b_j\mid b_{j+1}$ and $\limsup_{j\to+\infty}W_j=+\infty$. The full contact set has $\limsup_{N\to+\infty} D_N<1$.
\end{theorem}
\begin{proof}
Use Mastrostefano \cite{mastro}, Theorem 1.1: for any fixed $M\ge2$ and all sufficiently small fixed $\lambda>0$, there are $\gg_{M,\lambda}X$ integer starts $n\le X$ with exactly $M$ primes in $[n,n+\lambda\log n]$. Choose $\lambda<\frac{\kappa}{4}$. Apply through $\frac{X}{2}$ and discard a small initial fraction of starts so $n\asymp X$. Each exceptional threshold spoils $O(\log X)$ starts. Lemma~\ref{lem:full} shows their total is $o(X)$. Thus $\gg X$ clean starts remain.

On their $M$ consecutive ordinary edges \eqref{eq:expansion} makes elementary slopes strictly increasing. All $M-1$ internal vertices are below the chords of their immediate neighbours and cannot contact. By cofinality these edges lie in one interval between successive selected contacts. Eventual concavity follows from $\kappa>0$, so Lemma~\ref{lem:tie} gives unique endpoints and all $M$ fresh primes divide their quotient. The windows occur in every tail.

With $M=2$, at most $O(\log X)$ starts mark the same skipped vertex; hence $\gg \frac{X}{\log X}$ distinct skipped vertices occur before coordinate $X$. Taking $X=z_N$ and using Lemma~\ref{lem:full} proves the strict upper-density bound.
\end{proof}

\begin{lemma}[Index gaps and factor counts]\label{lem:gaps}
Let $b_j=a_{c_j}$ be cofinal, and suppose that each $b_j$ is the unique classical maximizer at some noncritical parameter. Let $E_j$ count exceptional numerical edges in the interval from $b_j$ to $b_{j+1}$. Then $b_j\mid b_{j+1}$ and
\[
0\le L_j-W_j\le E_j,\qquad \sum_{j\le J}E_j=o(c_{J+1}).
\]
Moreover, for every fixed $M$, all sufficiently late intervals with $W_j\le M$ satisfy $L_j\le \frac{3W_j}{2}$.
\end{lemma}
\begin{proof}
Chronological comparison of the noncritical parameters gives $b_j\mid b_{j+1}$. Let $O_j$ be the number of untied first-prime edges in the interval, so $L_j=O_j+E_j$. These edges introduce $O_j$ distinct primes dividing $b_{j+1}/b_j$. Let $Q_j$ count the remaining prime divisors of this quotient, so $W_j=O_j+Q_j$. Each of the latter primes requires an exceptional event. No endpoint is an interior tied state, so the interval contains complete tied levels; an isolated event has one numerical edge and a double level has three edges for two events. Hence $0\le Q_j\le E_j$, and $L_j-W_j=E_j-Q_j$, proving the first two inequalities. The intervals are edge-disjoint. With $X=z_{c_{J+1}}$, Lemma~\ref{lem:full} gives both $\sum_{j\le J}E_j=O(\sqrt X/\log X)$ and $c_{J+1}\sim\pi(X)$, after absorbing the fixed initial terms. This proves the little-$o$ estimate.

For the last assertion, let $z^-\le z^+$ be the least and greatest event coordinates in the interval. At most $M$ first-prime events occur when $W_j\le M$. If $z^+/z^-$ did not tend to one uniformly on these late intervals, a fixed multiplicative interval would, by the PNT, contain arbitrarily many primes and hence arbitrarily many first-prime events, a contradiction. Since $\phi(z)\sim(z\log z)^{-1}$, also $\phi(z^+)/\phi(z^-)\to1$.

With $S_b=p+\cdots+p^b$, $S_{b+1}\ge2S_b$, and $x=1/S_b\le1/2$, one has
\[
\frac{F(p,b+1)}{F(p,b)}\le\frac{\log(1+\frac{x}{2})}{\log(1+x)}\le\frac{1+x}{2}\le\frac34,
\]
where the middle bound uses $\log(1+x)\ge x/(1+x)$ and $\log(1+x/2)\le x/2$. If two consecutive events $(p,b)$ and $(p,b+1)$ occurred in the interval, monotonicity of $\phi$ and their event coordinates would give
\[
\phi(z^+)\le F(p,b+1)\le\frac34F(p,b)\le\frac34\phi(z^-),
\]
contradicting the preceding limit. Thus each prime has at most one event in such an interval, so the event count is $W_j$. Single events give one edge and double levels give three edges for two events, whence $L_j\le3W_j/2$. In particular, unbounded $L_j$ is equivalent to unbounded $W_j$ in this setting.
\end{proof}

\begin{corollary}[Completed-face divergence at critical curvature]\label{cor:faces}
In the setting of Theorem~\ref{thm:main} with $\lim_{t\to+\infty}K_f(t)=1$, suppose $C_{k,f}$ is cofinal. By Lemma~\ref{lem:tie}, choose $j_0$ such that $b_j\mid b_{j+1}$ for all $j\ge j_0$. All sums below run over $j_0\le j\le J$. Then
\[
\sum_{j_0\le j\le J}W_j\sim\sum_{j_0\le j\le J}L_j\sim c_{J+1},\qquad
\lim_{J\to+\infty}\frac{1}{J}\sum_{j_0\le j\le J}L_j=+\infty,\qquad
\lim_{J\to+\infty}\frac{1}{J}\sum_{j_0\le j\le J}W_j=+\infty.
\]
For every fixed $M\in\N^*$,
\[
\lim_{J\to+\infty}\frac{\sum_{j_0\le j\le J,\ W_j\ge M}L_j}{\sum_{j_0\le j\le J}L_j}=1.
\]
\end{corollary}
\begin{proof}
Since $K_f(t)\to1$, $f''(t)<0$ eventually, so Lemma~\ref{lem:tie} supplies $j_0$. Theorem~\ref{thm:main} gives $D_N\to0$, hence $J/c_{J+1}\to0$. Telescoping gives $\sum_{j_0\le j\le J}L_j=c_{J+1}-c_{j_0}\sim c_{J+1}$. Lemma~\ref{lem:gaps} gives
\[
0\le\sum_{j_0\le j\le J}L_j-\sum_{j_0\le j\le J}W_j
\le\sum_{j_0\le j\le J}E_j=o(c_{J+1}),
\]
which proves the equivalents and the two divergent means. For faces with $W_j<M$, the same lemma eventually gives $L_j\le3W_j/2$, so their total $L_j$-mass is $O_M(J)$. Since $J/c_{J+1}\to0$, their contribution to the last ratio tends to zero. All averages here are over completed faces; the last ratio weights faces by $L_j$. No probability model or CA-index-weighted average is invoked.
\end{proof}

\subsection{The arithmetic families \texorpdfstring{$A_k$ and $Q_k$}{Ak and Qk}}\label{subsec:families}
For fixed $k\in\N^*$ we single out two standard choices of abscissa, both with curvature tending to one.

\begin{itemize}
\item \emph{Arithmetic families.} For $a>0$ and $\beta\in]0,1[$, take $f(t)=\exp(a(\log t)^\beta)$; the contact set $C_{k,f}$ is denoted $A_k(a,\beta)$. For $a>0$ and $\eta>1$, take $f(t)=\exp(a(\log\log t)^\eta)$; the contact set is denoted $Q_k(a,\eta)$.
\end{itemize}
Both families have $\lim_{t\to+\infty}K_f(t)=1$ by the table in \S\ref{sec:curvature}. The following consequence of Theorem~\ref{thm:main} applies the density statement to them; the cofinality and face-statistics statements use the results of this section.

\begin{corollary}[Arithmetic critical families]\label{cor:families}
For every fixed $k\in\N^*$, $a>0$, $\beta\in]0,1[$ and $\eta>1$, the sets $A_k(a,\beta)$ and $Q_k(a,\eta)$ are cofinal and have zero relative CA density unconditionally. For both families, the conclusions of Corollary~\ref{cor:faces} hold without the Riemann hypothesis or a prime-gap hypothesis.
\end{corollary}
\begin{proof}
The curvature table and Theorem~\ref{thm:main} give zero relative density. For either family, $Y/X\to0$ and $Y\to+\infty$. Hence every $\lambda>0$ admits a maximizer of $Y-\lambda X$, and maximizing indices escape every finite initial set as $\lambda\downarrow0$, proving cofinality (compare Musin v2 \cite{musin2}, Theorem~3.2). Corollary~\ref{cor:faces} then supplies the completed-face conclusions.
\end{proof}

\section{Conclusion and open questions}\label{sec:conclusion}
Theorem~\ref{thm:main} gives unconditional critical sparsity, and Corollary~\ref{cor:faces} describes completed faces at critical curvature. Open questions include effective rates for $D_N$, extension from global regularity to regularity only on a late tail, and quantitative contact-rooted margin statistics. The finite-prefix computations do not decide these questions.

\paragraph{Formal verification and scope.}
The Lean development at \url{https://github.com/LouisMlt/ca-contact-jumps-stat}, commit \href{https://github.com/LouisMlt/ca-contact-jumps-stat/tree/c17d6892b523c06645f77d4a28a18cd70456ff5f}{\texttt{c17d689}}, formalizes the global-regularity variant of the central density argument and the supercritical exclusion. The classical scale, PNT, tie-multiplicity and sieve inputs are stated as premises. The numerical prefix study and an extension to functions regular only on a late tail are not covered. Saved CI records report build and declaration/axiom checks; no new replay is claimed for this condensed presentation.

\paragraph{AI assistance.}
AI tools assisted with the research and manuscript under the author's direction and review; they were not authors or contributors.

\appendix
\section{Proof of the full-sequence estimates}\label{app:fullseq}
\begin{proof}
\noindent\emph{Exponent events and ties.}\par
The classical independent exponent maximization rule \cite{alaoglu} says the exponent increment is mandatory, forbidden, or optional according as $F(p,b)$ is greater than, less than, or equal to $\varepsilon$. At most two events share a level. Three simultaneous events would involve three different primes with rationally independent logarithms. The six exponentials theorem applied to $1,\varepsilon$ and these three logarithms would make one of the six rational numbers $p,q,r,p^\varepsilon,q^\varepsilon,r^\varepsilon$ transcendental \cite{lang}, a contradiction. The four states at a double level are those in Erd\H{o}s--Nicolas, Proposition~4(d) \cite{erdos}. Here $\varepsilon$ is irrational because a positive rational exponent of a prime giving a rational result must be integral, whereas $p^\varepsilon\in]1,2[$. At a double level with $p<q$, the ordered transitions are $A\to Ap$ (multiplier $p$), $Ap\to Aq$ (multiplier $q/p$), and $Aq\to Apq$ (multiplier $p$), with logarithmic widths $\log p$, $\log(q/p)$, and $\log p$, respectively. Equal classical objective values give the stated identity.

\noindent\emph{The reference state.}\par
The reference is a noncritical maximizer: its factorization is $55440=2^{4}\cdot 3^{2}\cdot 5\cdot 7\cdot 11$. At $\varepsilon=\frac{1}{30}$, for each of these primes one checks $(S_b+1)^{30}>pS_b^{30}$ and $(S_{b+1}+1)^{30}<pS_{b+1}^{30}$, where $S_b=p+\cdots+p^b$ and $b$ is its exponent. For omitted primes, $F(p,1)=\phi(p)$ and monotonicity of $\phi$ reduce the check to $F(13,1)<1/30$, equivalent to $14^{30}<13^{31}$.

\noindent\emph{Counting exceptional events.}\par
For $u\ge1$,
\[
\frac1{u+1}\le\log(1+u^{-1})\le\frac1u.
\]
Consequently, at an event $(p,b)$ of coordinate $z$, with $S_b=p+\cdots+p^b$,
\begin{equation}\label{eq:event-coordinate-comparison}
p^b\log p\le S_b\log p\le(z+1)\log z.
\end{equation}
For $b\ge2$, $S_b>p$, so $F(p,b)<F(p,1)=\phi(p)$ and hence $z>p$; for $b=1$, $z=p$. Thus $0<\Delta t=\log p\le\log z$.

For $b\ge2$ and $z\le X$, \eqref{eq:event-coordinate-comparison} gives $p^b\log p\le2X\log X$. For $b=2$, primes $p<X^{1/4}$ number at most $X^{1/4}$, while those with $p\ge X^{1/4}$ satisfy $p^2\le8X$ and hence number $O(\sqrt X/\log X)$ by the PNT. For $b\ge3$, $p\ll(X\log X)^{1/3}$ and $b\ll\log X$, contributing $O(X^{1/3}(\log X)^{4/3})=o(\sqrt X/\log X)$. Every double level includes a higher-power event since first-prime thresholds are distinct. All three of its edges are exceptional. Counting events, and their logarithmic weights (each at most $\log X$), gives the index and $t_i$ estimates.

\noindent\emph{Euler product and window alignment.}\par
Fix a late state of coordinate $z$, let $P$ be its largest prime divisor, and let $e_p$ be its exponent at $p$. First-prime events occur at $z=p$ in increasing prime order, so the prime support is an initial segment of the primes and $P\le z$. Thus
\[
\rho(a)=\prod_{p\le P}\frac{1-p^{-e_p-1}}{1-p^{-1}}.
\]
For each fixed $p$, $e_p\to\infty$ as $z\to\infty$, because $F(p,B)>0$ for every fixed $B$ and $\phi(z)\to0$. Since $0\le p^{-e_p-1}\le p^{-2}$ and $\sum_pp^{-2}<\infty$, dominated convergence gives $\sum_{p\le P}p^{-e_p-1}\to0$, and hence $\prod_{p\le P}(1-p^{-e_p-1})\to1$. The interval $(P,z]$ contains at most one prime, namely the possible first-prime member of the current double level; therefore $\prod_{P<p\le z}(1-p^{-1})\to1$. Mertens' theorem now yields
\[
\rho(a)
=\prod_{p\le P}(1-p^{-e_p-1})
 \prod_{p\le z}(1-p^{-1})^{-1}
 \prod_{P<p\le z}(1-p^{-1})
\sim e^\gamma\log z.
\]

For the window assertion, let $E(Z)=O(\sqrt Z/\log Z)$ be the number of exceptional edges with $z_i\le Z$. For fixed $r$, at most $(2r+1)E(z_{N+r})+O_r(1)$ indices $i\le N$ have an exceptional edge in their radius-$r$ window; the finitely many boundary indices are excluded. Since $z_{N+r}\sim z_N$ and $N\sim\pi(z_N)$, this is $o(N)$. On every remaining window, consecutive numerical edges are untied first-prime events. First-prime thresholds are $\phi(p)$, which strictly decreases with $p$; hence the corresponding primes are consecutive and their event coordinates are $z=p$.
\end{proof}

\clearpage
\section{Curvature calculations}\label{app:curvature}
For a regular $f$, use
\[
K_f(t)=-t\,\frac{d}{dt}\Bigl(\log f'(t)\Bigr).
\]
For each family in \S\ref{sec:curvature}, compute $\log f'(t)$ up to an additive constant independent of $t$:
{\small
\[
\begin{array}{c|l}
f(t)&\log f'(t)\ \text{(up to an additive constant)}\\ \hline
t^\alpha&
\log\alpha+(\alpha-1)\log t\\[3pt]
e^{a(\log t)^\beta}&
a(\log t)^\beta+(\beta-1)\log\log t-\log t\\[3pt]
e^{a(\log\log t)^\eta}&
\begin{gathered}
a(\log\log t)^\eta+(\eta-1)\log\log\log t\\
-\log\log t-\log t
\end{gathered}\\[5pt]
(\log t)^k&
(k-1)\log\log t-\log t
\end{array}
\]
}
Applying $-t\,d/dt$ gives the formulas tabulated in \S\ref{sec:curvature}. Explicitly, all the following limits are taken as $t\to+\infty$:
\[
\lim_{t\to+\infty}K_f(t)=
\begin{cases}
1-\alpha,&f(t)=t^\alpha,\\[2pt]
1,&f(t)=e^{a(\log t)^\beta},\\[2pt]
1,&f(t)=e^{a(\log\log t)^\eta},\\[2pt]
1,&f(t)=(\log t)^k.
\end{cases}
\]
Here $a>0$, $0<\alpha<1$, $0<\beta<1$, $\eta>1$, and $k\in\N^*$ is fixed.

\end{document}